\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Sharp dimension-uniform noisy recovery of reflected Gaussian cross-bins}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study a finite Gaussian reflected-transition interface when each centre measurement returns the full signed directional spectrum with bounded joint total-variation error. Even with a known grid and common known source pair, the dimension-uniform minimax error of a target cross-bin is of order $\delta\log(1/\delta)/\log\log(1/\delta)$. A finite Chebyshev menu attains this rate. The matching lower bound holds for the entire corrupted continuum, by localized Fej\'er polynomials realized through positive squared edges of bounded Hermitian sources. This is a finite exact-reflection model, not a physical gravitational gluing or realizability theorem.
\end{abstract}

\section{Observation contract}
The Gaussian amplitude and reflected endpoint factors in a null-cone quantization proposal \cite[Eqs.~(5.38), (E.12)--(E.13), Sec.~7.1]{ch} motivate the following finite transition interface. Our result concerns its noisy observation problem alone. It does not identify the model with the full gravitational reduced action, its fixed-area incoming states, or matching and gluing conditions.

Fix $S,\sigma,B>0$, $c_0=3S/4$, and a known positive-gap bin $J\subset(0,S)$ containing a nonempty open interval. Let $s_i\in(0,S)$, $1\le i\le N$, be distinct known sites, with no lower spacing bound and no upper bound on $N$. Define
\[
 w_s(c)=e^{-s/2-(s-c)^2/(4\sigma^2)},\quad
 K(s,c)=w_s(c)^2,\qquad Z(c)=\sum_iK(s_i,c).
\]
The preparation is the normalized pure site-pair state $Z(c)^{-1/2}\sum_iw_{s_i}(c)|i,i\rangle$, with an optional common unit hidden vector $\xi$ across centres. A pure extension of this pure site restriction factors in precisely this way. In the scalar model, $H=H^*$ has norm at most $B$ and transition squares $t_{ji}=|H_{ji}|^2$. In the fixed-local-source model, two Hermitian block matrices $H_R=[V_{ji}]$ and $H_L=[U_{ij}]$, each of norm at most $B$, act on distinct local site-hidden factors and commute as tensor extensions. The exact reflection rule is
\begin{equation}\label{refl}
 (V_{ji}\otimes I)\xi=(I\otimes U_{ij})\xi .
\end{equation}
The reflected sign is minus on the left amplitude. The two amplitudes at pair $(j,i)$ are therefore $w_{s_i}(c)/\sqrt Z$ and $-w_{s_j}(c)/\sqrt Z$ times the same hidden vector. Put $t_{ji}=\|(V_{ji}\otimes I)\xi\|^2$. In either model,
\begin{equation}\label{mass}
 t_{ji}=t_{ij}\ge0,\qquad \sum_{ij}t_{ji}\le NB^2.
\end{equation}
Indeed in the hidden case reshape $\xi$ into a Hilbert--Schmidt matrix $X$ and set $T_{ji}=U_{ij}^{\mathsf T}$, so $V_{ji}X=XT_{ji}$. The opposite labels supply adjoints. From these identities $XX^*$ commutes with each $V_{ji}$: $VXX^*=XTX^*=XX^*V$. Trace cyclicity gives $\operatorname{Tr}(V^*VXX^*)=\operatorname{Tr}(VV^*XX^*)$, proving symmetry. For each $i$, the sum over $j$ of squares is the norm squared of $H_R$ applied to the site $i$ with unit hidden vector, at most $B^2$. The scalar proof is the same norm estimate.

At gap $D=s_j-s_i$, the unnormalized right directional and reflected cross weights are
\[
 R_D(c)=\sum_{s_j-s_i=D}t_{ji}K(s_i,c),\qquad
 C_D(c)=\sum_{s_j-s_i=D}t_{ji}w_{s_i}(c)w_{s_j}(c).
\]
The normalized right spectrum is $R_D(c)/Z(c)$ and the left spectrum is $R_{-D}(c)/Z(c)$. At each legal centre $c\in(0,S)$ the joint record, including all signed gaps in both directions, has adversarial absolute-sum error at most $\delta$ (a different total-variation factor of two changes constants only). If a corrupted measure contains atoms off the known grid gaps, discarding them cannot increase the error. There are no boost observations. The target is the real nonnegative cross-bin
\[
 T=\frac1{Z(c_0)}\sum_{D\in J}C_D(c_0).
\]
We consider arbitrary deterministic finite centre-query algorithms, including adaptive choice, with known grid and, in the local model, known source matrices. The minimax risk takes the supremum over all admissible finite grids and sources; the grid/source pair in a lower-bound construction may depend on $\delta$ but is fixed in both possible worlds during querying.

\begin{theorem}\label{main}
For fixed $S,\sigma,B,J$, the dimension-uniform worst-case minimax absolute error satisfies, as $\delta\downarrow0$,
\[
 \mathcal R(\delta)=\Theta\!\left(\delta\frac{\log(1/\delta)}{\log\log(1/\delta)}\right).
\]
The upper bound uses $O(\log(1/\delta)/\log\log(1/\delta))$ predetermined legal centres. The lower holds even with the entire corrupted directional continuum, including in the fixed-known-source model with two matching scalar sectors and exact reflection.
\end{theorem}

\section{Uniform upper from aggregate analytic interpolation}
Completing the squares gives, for $D>0$,
\begin{align}
 K(s+D,c)&=e^{-D}K(s,c-D),\
 w_s(c)w_{s+D}(c)&=\rho_DK(s,c-D/2),
 \quad\rho_D=e^{-D/2-D^2/(8\sigma^2)} .
\end{align}
Consequently $R_{-D}(c)=e^{-D}R_D(c-D)$ and $C_D(c_0)=\rho_D R_D(z_D)$ at centre $c_0$, with $z_D=c_0-D/2\in(S/4,3S/4)$ in the latter formula. We use the notation $C_D(c_0)$ for this target. The true known $Z$ satisfies
\[
 z_*N\le Z(c)\le N,\qquad z_*=e^{-S-S^2/(2\sigma^2)}>0
 \quad(0\le c\le S).
\]
Set
\[
 F_D(c)=\frac{e^{c^2/(2\sigma^2)}}N R_D(c)
 =\sum_{s_j-s_i=D}\frac{t_{ji}}N e^{-s_i-s_i^2/(2\sigma^2)}
 e^{s_ic/\sigma^2}.
\]
Total positive coefficient mass over all $D>0$ is at most $B^2$ by \eqref{mass}. Conversion from each normalized right record multiplies error by $Z(c)e^{c^2/(2\sigma^2)}/N$, uniformly bounded. Thus the sum of the errors of the positive-gap $F_D$ at each query is at most $C\delta$. Here and below constants may depend on fixed model parameters and $J$, never on the grid or $N$.

Taylor expansion of each exponential in $c$ through degree $k-1$ yields polynomials $P_D$ with the aggregate estimate
\begin{equation}\label{tail}
 \sum_{D>0}\sup_{c\in[0,S]}|F_D(c)-P_D(c)|\le C(C_1/k)^k.
\end{equation}
Indeed each exponential remainder is at most $e^{S^2/\sigma^2}(S^2/\sigma^2)^k/k!$, and coefficient mass is bounded before summing. Query the interior Gauss--Chebyshev centres $c_i=S(1+\cos\theta_i)/2$, $\theta_i=(2i-1)\pi/(2k)$, $1\le i\le k$. Discrete cosine orthogonality gives the degree $k-1$ cardinal polynomial on $[-1,1]$
\[
 \ell_i(x)=k^{-1}\left(1+2\sum_{l=1}^{k-1}\cos(l\theta_i) T_l(x)\right).
\]
Since $|T_l(x)|\le1$, each $\|\ell_i\|_\infty\le2$. Here we need the sum of individual suprema, not the Lebesgue function at a common argument: different gaps use different shifted centres.

Let $\widetilde F_D$ be the polynomial interpolant of its noisy converted data. Rescaling the cardinal arguments to $[0,S]$ and using exact interpolation of $P_D$ gives
\[
 \sum_{D\in J}|\widetilde F_D(z_D)-F_D(z_D)|
 \le Ck\delta+C(1+2k)(C_1/k)^k.
\]
For the noise, sum each tag's error over $D$ before multiplying by the individual cardinal supremum; for the approximation use \eqref{tail}. The estimator
\[
 \widetilde T=\frac N{Z(c_0)}\sum_{D\in J}
 \rho_D e^{-z_D^2/(2\sigma^2)}\widetilde F_D(z_D)
\]
inherits the bound because the remaining factors are uniformly bounded. Choose\[k=\left\lceil C_2\frac{\log(1/\delta)}{\log\log(1/\delta)}\right\rceil\]
with sufficiently large $C_2$. This proves the upper bound and the stated finite menu.

\section{Continuum lower: many localized gap rows}
Choose a nondegenerate closed interval $[D_-,D_+]\subset\operatorname{int}J$ strictly inside $(0,S)$, and $k\ge2$ evenly spaced gaps $D_j$ in it. Both $z_j=c_0-D_j/2$ and $y_j=c_0+D_j/2$ have spacing comparable to $1/k$. The latter points need not be legal centres; they describe the negative-direction localization.

Choose $h=h_0/k$ with fixed $h_0<\min(D_-,S-D_+)$. In each gap group place edges with starts $s_{jl}=a_j+lh$, $0\le l<k$, and endpoints $s_{jl}+D_j$. The interval of legal $a_j$ is nonempty, and the group width is smaller than $D_j$. Sequentially choose the $a_j$ to avoid finitely many collisions with previously placed vertices. Thus all $N=2k^2$ sites are distinct and the active edges vertex-disjoint.

\subsection{Fej\'er mirrors and both signed directions}
On $u\in[-S,S]$, let
\[
 x_h(u)=
 \frac{2e^{hu/\sigma^2}-e^{hS/\sigma^2}-e^{-hS/\sigma^2}}
 {e^{hS/\sigma^2}-e^{-hS/\sigma^2}},
 \qquad\theta(u)=\arccos x_h(u),\quad \theta_j=\theta(z_j).
\]
The map $x_h$ is increasing onto $[-1,1]$, with uniform positive lower derivative bound (also as $h\downarrow0$). Since cosine is $1$-Lipschitz, $|\theta(u)-\theta(v)|\ge c|u-v|$. The $\theta_j$ stay away from both $0$ and $\pi$ uniformly, by the fixed interior location of $z_j$.

The normalized Fej\'er kernel
\[
 \mathcal K_k(t)=\left(\frac{\sin(kt/2)}{k\sin(t/2)}\right)^2
 =\frac1k+\frac2k\sum_{l=1}^{k-1}(1-l/k)\cos(lt)
\]
has value $1$ at multiples of $2\pi$, and obeys
$0\le\mathcal K_k(t)\le C/(1+k^2\operatorname{dist}(t,2\pi\mathbb Z)^2)$ by the finite geometric sum and the sine lower bound on a half-period. Define the mirror polynomial
\[
 P_j(x_h(u))=\mathcal K_k(\theta(u)-\theta_j)+
                 \mathcal K_k(\theta(u)+\theta_j).
\]
The sine terms cancel, leaving a real polynomial of degree at most $k-1$ in $x_h$ (use $\cos(l\theta)=T_l(\cos\theta)$). It is nonnegative on the entire interval and $P_j(x_h(z_j))\ge1$.

For any legal $c$, the first kernel at $c$ is bounded by $C/(1+k^2|c-z_j|^2)$; when evaluated at $c-D_j\in[-S,S]$ it is bounded by $C/(1+k^2|c-y_j|^2)$. Since both lattices have step comparable to $1/k$, summation is bounded by a constant times $\sum_{m\in\mathbb Z}(1+m^2)^{-1}$. The mirror angular sum is uniformly away from $2\pi\mathbb Z$ because $\theta_j$ is away from the endpoints, so each mirror term contributes at most $Ck^{-2}$. This proves the simultaneous continuum bound
\begin{equation}\label{sum}
 \sup_{0<c<S}\sum_{j=1}^k
 [P_j(x_h(c))+P_j(x_h(c-D_j))]\le C .
\end{equation}

\subsection{Exact Gaussian rows and bounded sources}
Expand $P_j(x_h(u))=\sum_{l=0}^{k-1} b_{jl}e^{lhu/\sigma^2}$. The coefficient absolute sum of $T_l$ is bounded by $3^l$ via the Chebyshev recurrence. The affine transform from $X=e^{hu/\sigma^2}$ to $x_h$ has coefficient absolute sum $O(1/h)=O(k)$. Thus all $|b_{jl}|\le\exp(Ck\log k)$ by the Fej\'er cosine expansion and affine substitution.
Set
\[
 v_{jl}=b_{jl}e^{s_{jl}+s_{jl}^2/(2\sigma^2)},\qquad
 E_j(u)=\sum_l v_{jl}K(s_{jl},u)
 =e^{-u^2/(2\sigma^2)+a_ju/\sigma^2}P_j(x_h(u)).
\]
The prefactor is bounded above and below by positive constants uniformly on $[-S,S]$. In particular $E_j\ge0$, $E_j(z_j)\ge c>0$, and \eqref{sum} also holds for the $E_j$.

Put $\lambda=N\delta/C_0$ with $C_0$ a sufficiently large fixed constant and actual edge squares
\[
 q_{jl}^{\pm}=B^2/2\pm\lambda v_{jl}.
\]
Choose $k=\lfloor c_2\log(1/\delta)/\log\log(1/\delta)\rfloor$ for sufficiently small fixed $c_2>0$. Then $\log(\lambda\max |v_{jl}|)\le-\log(1/\delta)+Ck\log k+O(\log k)$ tends to minus infinity. For sufficiently small $\delta$, all squares lie in $[B^2/4,3B^2/4]$. Define $H^\pm$ with real symmetric edge entries $\sqrt{q_{jl}^\pm}$, all other entries zero. Each is a direct sum of two-site off-diagonal blocks, hence norm at most $\sqrt3 B/2$. Coincident geometric gaps from nonedges give no contribution.

The difference of the two right raw directional records equals $2\lambda E_j(c)$ on $D_j$ and $2\lambda e^{-D_j} E_j(c-D_j)$ on $-D_j$, zero otherwise. The joint right and left normalized signed record difference has absolute sum
\begin{equation}\label{noise}
 \frac{4\lambda}{Z(c)}\sum_j[E_j(c)+e^{-D_j}E_j(c-D_j)]\le2\delta
 \quad(0<c<S),
\end{equation}
by \eqref{sum}, known normalization, and $C_0$ large enough. Both orientations and both directional channels are charged. At the target, every selected $D_j$ belongs to $J$ and
\begin{equation}\label{separation}
 T^+-T^-=
 \frac{2\lambda}{Z(c_0)}\sum_j\rho_{D_j}E_j(z_j)
 \ge c\lambda k/N\ge c' k\delta.
\end{equation}
All summands are positive, so no cancellation occurs. The pointwise midpoint of the complete continuum records is admissible with joint error at most $\delta$ in each world by \eqref{noise}. An estimator given this identical continuum data has error at least half \eqref{separation} in one world; any adaptive finite-query policy receives identical replies by induction.

\subsection{One common known local source pair}
The same lower construction holds with known sources. Use two-dimensional hidden spaces on both sides and set
\[
 V_{ji}=\operatorname{diag}(H^+_{ji},H^-_{ji}),\qquad U_{ij}=V_{ji}^{\mathsf T}.
\]
The local sources are direct sums of the capped scalar matrices, Hermitian and commuting across factors. The hidden pure states $\xi_+=|+,+\rangle$ and $\xi_-=|-,-\rangle$ satisfy every labelled reflection equation \eqref{refl}, are fixed across centres in their respective worlds, and have identical incoming site restrictions. The two strings of scalar block values differ because \eqref{separation} is nonzero, hence there are exactly two distinct matching scalar types. The common known grid and sources cannot distinguish the corrupted midpoint oracle. Together with the upper bound this completes Theorem~\ref{main}.

\section{Interpretation and boundaries}
The rate arises from a joint absolute-sum measurement error evaluated at many different shifted arguments: a common-point interpolation bound is not enough, and localized rows create a compensating lower bound. This is a dimension-uniform statement over all finite grids and source pairs. In particular our lower uses $2k^2$ sites and sources which may vary with noise precision, though fixed within each experiment. A fixed finite grid instead admits finitely many shifted-centre reads and a grid-dependent Lipschitz constant. If a known pair has only one matching sector, its exact reflected target may already be fixed; that smaller class is not the present minimax class.

We have not established a result for independent per-gap errors, unknown normalizations, approximate reflection, boost measurements, fixed positive area spacing, or the physical realization of these constructions in the gravitational source algebra. The conclusion is precisely a limitation of noisy recovery in the stated finite Gaussian reflected interface.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript. The companion diagnostic archive is retained by the author; the proofs are self-contained.

\end{document}